\documentclass[11pt]{article}
\usepackage[a4paper,left=26mm,right=26mm,top=23mm,bottom=24mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsfonts,mathtools,amsthm}
\usepackage{txfonts}
\usepackage{booktabs,array,enumitem,microtype,mathrsfs,float,needspace}
\usepackage{fancyhdr}
\newcommand{\runningtitle}{Recovering implications from fixed-point data}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{url}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{bookmarksnumbered=true,
  pdfauthor={Yangcheng Li},
  pdftitle={Sharp Thresholds for Recovering Implications from Fixed-Point Data},
  pdfkeywords={finite groups, implications, marks, fixed points, Mobius inversion}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\newtheorem{example}[theorem]{Example}
\newcommand{\F}{\mathbb F}
\newcommand{\Q}{\mathbb Q}

\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Out}{Out}

\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\begin{document}
\title{Sharp Thresholds for Recovering Implications\\ from Fixed-Point Data}

\author{Yangcheng Li\thanks{Email: \texttt{liyc@m.scnu.edu.cn}.}\\[3pt]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou 510631, Guangdong, China}
\date{}
\maketitle

\begin{abstract}
A finite group acts on a finite set of objects with invariant predicates. For each implication and each tuple of at most $t$ group elements, suppose we know either whether its entries fix a common counterexample or how many they fix. How small must the counterexample sets be for these data to determine all implications on every subgroup's fixed points? The first possible failure for truth values occurs at size $5$ for $t=1$ and $2(2^{t+1}-1)$ for $t\ge2$. For counts it occurs at $\prod_{i=0}^t(1+2^i)$. Below the latter bound even the actions on the counterexample sets are determined up to isomorphism. We classify the minimum actions witnessing failure for existence data and the pairs with indistinguishable counts at the first possible degree. The counting argument uses a sharp lower bound on the sum of the absolute values of the subgroup M\"obius function at fixed generator number. The same counting threshold governs simultaneous conjugacy of permutations and reconstruction of systems of partial bijections from common return counts.
\end{abstract}


\section{Two ways to observe an implication}\label{sec:main}

Suppose one can test any two symmetries of a finite system. For each proposed implication one learns whether a counterexample is fixed by both. If every implication has at most $13$ counterexamples, this suffices to decide all implications on the objects fixed by any subgroup. At $14$ it can fail. Counting the common fixed counterexamples raises the guarantee to $29$. At $30$ an implication can remain undecided even if we know the action of each two-generator subgroup up to a separate relabelling for each subgroup.

\subsection{The observation model}

Let a known finite group $G$ act on a finite set $X$. Each object has a profile $\sigma(x)\subseteq\mathcal P$, the set of predicates it satisfies from a finite labelled family $\mathcal P$. We assume $\sigma(gx)=\sigma(x)$ for $g\in G$. For $A\le G$ put $X^A=\{x:ax=x\text{ for all }a\in A\}$. For a premise $S\subseteq\mathcal P$ the implication closure is
\[
 c_A(S)=\{P\in\mathcal P:\ \text{every }x\in X^A\text{ with }S\subseteq\sigma(x)
                                      \text{ satisfies }P\}.
\]
This includes the vacuous case. For a rule $R=(S\Rightarrow P)$ define the $G$-set and its fixed-point counts, or \emph{marks}, by
\[
 C_R=\{x\in X:S\subseteq\sigma(x),\ P\notin\sigma(x)\},\qquad
 m_R(A)=|C_R^A|.
\]
Thus $P\in c_A(S)$ exactly when $m_R(A)=0$. For example, the count for $\{P,Q\}\Rightarrow R'$ is the number of objects fixed by $A$ that satisfy both $P$ and $Q$ but fail $R'$. The labels are fixed throughout. The action on the objects is unknown.

Write $d(A)$ for the minimum number of generators of $A$, with $d(1)=0$. A test of arity $t\ge1$ specifies at most $t$ elements of $G$. Its common fixed points are those of the subgroup they generate. Repetitions and the identity are allowed. We compare two exact tables on all $B\le G$ with $d(B)\le t$. The \emph{truth table} reports $c_B(S)$ for every $S$. The \emph{count table} reports $m_R(B)$ for every $R$. The tests are indexed by the same group elements throughout. We ask for every $c_A$, including those with $d(A)>t$.

\subsection{Sharp thresholds}

\begin{theorem}[Two sharp reconstruction thresholds]\label{thm:two}
For $d\ge2$ put
\begin{equation}\label{eq:threshold}
 \beta_d=\begin{cases}5&d=2,\\ 2(2^d-1)&d\ge3,\end{cases}
 \qquad
 \nu_d=\prod_{i=0}^{d-1}(1+2^i).
\end{equation}
Put $t=d-1$. The following bounds hold uniformly over finite groups and invariant predicates.
\begin{enumerate}
\item Among systems with every $|C_R|<\beta_d$, the truth table through arity $t$ determines all closures. In fact,
\begin{equation}\label{eq:union}
 \boxed{\displaystyle c_A(S)=
       \bigcup_{\substack{B\le A\\ d(B)<d}}c_B(S).}
\end{equation}
\item If every $|C_R|<\nu_d$, the count table through arity $t$ determines every $C_R$ up to $G$-set isomorphism and hence all closures. A bound on the number of labels is unnecessary in both assertions.
\item Each strict inequality is best possible. At the indicated size there are two systems on equally many objects, with the same group and just one predicate, which give identical observations through $d-1$ and different closures at a $d$-generated subgroup. The counterexamples in the second assertion can even have isomorphic restrictions to each subgroup generated by fewer than $d$ elements.
\end{enumerate}
\end{theorem}

\begin{center}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Largest observed generator number $t$ & 1 & 2 & 3 & 4 & 5\\
\midrule
First possible failure with truth values & 5 & 14 & 30 & 62 & 126\\
First possible failure with counts & 6 & 30 & 270 & 4590 & 151470\\
\bottomrule
\end{tabular}
\end{center}

The bound applies to each rule separately. Their counterexample sets may have a much larger union. For truth values the bound is a promise on the systems being compared. For counts it is directly observable, since $m_R(1)=|C_R|$. The union in~\eqref{eq:union} requires no subsequent closure operation. Each valid implication at $A$ already holds at some tested subgroup, which can depend on the implication. Proposition~\ref{prop:complete} gives a procedure for the counting case by filling the subgroup table in increasing order of subgroup size.

For $|C_R|\le n$, the minimum universally sufficient positive arity in each model is the least $t\ge1$ with $n<\beta_{t+1}$ or $n<\nu_{t+1}$, respectively. Thus the two arities are
\[
 \log_2 n+O(1)\qquad\text{and}\qquad \sqrt{2\log_2 n}+O(1).
\]
Indeed $\log_2\nu_d=\binom d2+O(1)$ since $\sum_{i\ge0}\log_2(1+2^{-i})$ converges. For example, with $n=1{,}000$ one needs arity eight for truth values and four for counts in the worst case. Both statements assume the complete table up to the given arity. The number of queries can be large.

\subsection{Related work and proof strategy}

There are two different reasons why local tests can fail. For truth values, every tuple may fix some point even though the whole group fixes none. For counts, the difference of two actions may have zero marks on every proper subgroup. In the first problem we minimize the number of points needed to cover the tuples. In the second we minimize the size of two actions realizing a nonzero integer difference of marks.

\paragraph{Existence.}
For $t=1$ the minimum five and the $S_3$ action occur in Ahumada et al.~\cite[Theorem~6.1]{Fixating}. The same example appears in the study of polynomials with roots modulo every integer~\cite{Berend}. Normal covers count conjugacy classes of subgroups~\cite{GL}, and the $2$-covering number counts individual subgroups covering pairs~\cite{GK}. In our problem an orbit with stabilizer $H$ supplies all conjugates of $H$ at cost $[G:H]$. Cameron, Lucchini and Roney-Dougal~\cite[Section~2]{CLR} use an orbit for each class of maximal subgroups to test generation. Here only tuples of bounded length have to be covered. Section~\ref{sec:truth} gives the exact minimum and a second sharp bound when the group has no quotient $\F_2^{t+1}$.

\paragraph{Counts.}
Equality on cyclic subgroups is equality of permutation characters, also called Gassmann equivalence. See Webster~\cite{Webster} for small linearly equivalent sets and Bartel and Dokchitser~\cite{BD} for Brauer relations. The degree-six threshold at $t=1$ and the Klein-four example are known~\cite[Proposition~2.5 and Example~2.7]{LSZ}. For higher arity we use the subgroup lattice of a minimal subgroup on which two marks differ. The resulting M\"obius coefficients are classical~\cite{Gluck,Bouc}. Ganz~\cite[Lemmas~7.3--7.5]{Ganz} uses the absolute sum and prime divisibility for a different family of tests. Here the test subgroups are specified solely by their minimum number of generators. The estimate in Section~\ref{sec:mass} gives the minimum absolute sum for each generator number $r\ge2$, with a second sharp bound outside the $2$-groups. Sections~\ref{sec:counts} and~\ref{sec:global} use it to obtain the degree threshold and classify the entire joint image at equality.

Section~\ref{sec:complete} gives an effective completion rule for marks. Section~\ref{sec:applications} applies the thresholds to permutations, partial bijections and roots over intermediate fields. Reale~\cite{Reale} relates partial bijections to permutation actions and gives sufficient bounds for reconstruction from simultaneous returns. We obtain the exact universal threshold and describe all failures at the first possible size.

\section{When every small tuple fixes a point}\label{sec:truth}

We prove the truth assertion of Theorem~\ref{thm:two} by determining the minimum degree of a permutation action with no global fixed point in which every $t$ elements have a common fixed point. The point stabilizers give a cover by proper subgroups. The cost of an orbit with stabilizer $H$ is $[G:H]$, and the orbit supplies all conjugates of $H$. For a single element this is an index-weighted version of the normal covering problem, where the usual cost counts conjugacy classes of subgroups~\cite{GL}.

\begin{lemma}[Covering tuples]\label{lem:cover}
Let $a\ge2$ be an integer. Suppose a list of subgroups of a finite group $A$, each of index at least $a$, covers all ordered $s$-tuples, meaning that all entries of each tuple lie in one listed subgroup. The list has at least $1+a+\cdots+a^s$ members.
\end{lemma}
\begin{proof}
For $s=0$ a member is required for the empty tuple. For $s>0$ the members containing a fixed $g$ cover all $(s-1)$-tuples. If the list has length $l$, the mean number containing a uniform $g$ is at most $l/a$. The identity belongs to all $l$ members, and at least one element belongs to fewer. Thus the mean strictly exceeds the minimum. Induction and integrality give $l\ge a(1+\cdots+a^{s-1})+1$.
\end{proof}

\begin{lemma}[Hyperplane covers]\label{lem:planes}
Let $V$ be a finite-dimensional vector space over $\F_p$. If a family of hyperplanes covers every ordered $s$-tuple in $V$, it has at least $(p^{s+1}-1)/(p-1)$ members. At equality their defining directions are all the lines of an $(s+1)$-dimensional subspace of $V^*$.
\end{lemma}
\begin{proof}
The bound follows from Lemma~\ref{lem:cover}. We give the projection argument for the equality case of the Bose--Burton theorem~\cite{BoseBurton} used here. The directions meet every subspace of codimension at most $s$ by taking annihilators. If a line $\ell$ is missing, project to $V^*/\ell$. Inverse images show that the projected directions still have this property. The same lower bound applied on the dual of the quotient prevents two directions from merging. Thus the plane spanned by any two distinct directions contains no missing line. The union of the chosen lines is consequently a subspace. Its dimension follows by counting.
\end{proof}

\subsection{Two families of actions}

In the first family $E=\F_2^{t+1}$ acts on the disjoint union of $E/F$ for all hyperplanes $F<E$. Every $t$ elements lie in some $F$, and no point is fixed by $E$. The degree is $B_t=2(2^{t+1}-1)$.

In the second family let $V=\F_3^t$ and let an involution invert $V$. The group $V\rtimes C_2$ acts on the two cosets of $V$ and on $V/F$ by translations and inversion for each hyperplane $F<V$. The degree is
\[
                  D_t=2+3(3^t-1)/2=(3^{t+1}+1)/2 .
\]
A tuple of translations fixes both cosets. Otherwise choose a reflection from the tuple and replace every other reflection by its product with that reflection. The resulting at most $t-1$ translations lie in some $F$, and the reflection has a fixed point on $V/F$. No global fixed point exists. At $t=1$ this is $S_3$ on three letters and the two cosets of $A_3$.

\begin{theorem}[Common fixed points]\label{thm:boolean}
Let a finite group $A$ act on a finite set $Y$ with $Y^A=\varnothing$, and suppose every ordered $t$-tuple in $A^t$ has a common fixed point, where $t\ge1$. Then
\[
                     |Y|\ge\min(B_t,D_t)=\beta_{t+1}.
\]
At equality, after factoring out the kernel, the action is the second family for $t=1$, either family for $t=2$, and the first family for $t\ge3$.

Among groups $A$ with no quotient isomorphic to $\F_2^{t+1}$ the sharp bound is $D_t$ for each $t$, with only the second family at equality in the faithful quotient.
\end{theorem}

\begin{proof}
Replace each orbit $A/H$ by $A/J$ with $J$ a maximal proper subgroup containing $H$. Equivariant projection preserves the tuple condition and no new orbit has size one. This can only reduce the degree. Equality in either claimed lower bound thus forces all original stabilizers to have been maximal. We continue to write $Y$ for the resulting set.

Let $h$ be the number of two-point orbits. If these orbits suffice to cover all tuples, their kernels are hyperplanes in the largest elementary abelian $2$-quotient of $A$, pulled back to $A$. This quotient has dimension at least $t+1$, since otherwise one tuple would generate it. Lemma~\ref{lem:planes} gives $2h\ge B_t$ and identifies the first family at equality with no other orbits. Indeed, evaluation on the $(t+1)$-space of defining forms maps $A$ onto its dual, with kernel the intersection of the hyperplanes.

We show that if the two-point orbits miss a tuple, then $|Y|\ge D_t$, with equality only for the second family. If $h=0$, for each $g\in A$ the stabilizers of points in $Y^g$ cover all $(t-1)$-tuples and have index at least three. Hence $|Y^g|\ge(3^t-1)/2$. Its mean is the number of orbits and is strictly larger than this bound because the fixed-point count is nonconstant. Each orbit costs at least three points, giving $|Y|\ge3((3^t-1)/2+1)>D_t$.

\emph{Reduction to orbits of sizes two and three.}
Assume $h>0$. Let $M$ be the kernel on the union of these small orbits. The quotient $\Gamma=A/M$ embeds into a product of copies of $C_2$ and $S_3$. It has a series of normal subgroups with factors of order two or three, obtained by intersecting with a series of the product formed one coordinate at a time, using $1<A_3<S_3$. Every maximal subgroup of $\Gamma$ thus has index two or three. Indeed the first term of the series not contained in the subgroup supplements it, and the preceding term is contained in it.

Consequently every point stabilizer $J$ of index at least four satisfies $JM=A$. If the small orbits together miss a tuple, take independent uniform lifts of its image in $\Gamma^t$. Every lift still misses all the small orbits. For a remaining stabilizer $J$, every coset of $M$ meets $J$ in $|J\cap M|=|M|/[A:J]$ elements. The corresponding point is fixed with probability $[A:J]^{-t}\le4^{-t}$. The expected number of fixed points is at least one, so there are at least $4^t$ remaining points. Now $2h+4^t>D_t$.

\emph{What the three-point orbits must cover.}
Suppose the small orbits cover every tuple. Denote the number of three-point orbits by $m$. In $\Gamma$ take the kernel $U$ of all actions on pairs and all signs on triples. It is a subspace of $\F_3^m$ acting by translations. A Sylow $2$-subgroup $E$ maps isomorphically onto the elementary abelian quotient $\Gamma/U$, so $\Gamma=U\rtimes E$. Choose an $E$-fixed origin on each triple, possible by odd cardinality. The commuting involutions of $E$ give a decomposition $U=\bigoplus_\chi U_\chi$ over $\F_3$, with $\chi:E\to\{1,-1\}$, including the trivial character. On triple $j$ the action is
\[
              (u,e)x=\chi_j(e)x+\lambda_j(u_{\chi_j}).
\]
Indeed the coordinate projection of $U$ transforms by the sign $\chi_j$, so vanishes on the other summands. Its restriction $\lambda_j$ is nonzero by transitivity.

Choose $e_1,\ldots,e_t$ in $E$ missing all pairs. For arbitrary $u_1,\ldots,u_t$ the lifted tuple fixes a point on triple $j$ precisely when
\[
   \big(\lambda_j(u_{i,\chi})\big)_{i=1}^t\in\langle b_\chi\rangle,
   \qquad b_\chi=\big(1-\chi(e_i)\big)_{i=1}^t,\qquad \chi=\chi_j .
\]
For at least one character $\chi$, the triples of that character must suffice for every choice of the $t$ components in $U_\chi$. Otherwise choose a failing list separately in each summand and combine the lists to miss every triple.

If $b_\chi=0$, the kernels of these forms cover all $t$-tuples in $U_\chi$. Otherwise an invertible change of the $t$ coordinates takes $b_\chi$ to the first basis vector. The transformed inputs still range over all lists, and the kernels must cover every $(t-1)$-tuple. Lemma~\ref{lem:planes} gives at least $(3^t-1)/2$ triples, with a strict inequality in the zero case. This proves the bound $D_t$.

\emph{Equality.}
There is exactly one two-point orbit, all three-point orbits use the same character $\chi$, and there are no other orbits. The character equals the nontrivial character of the pair. Otherwise one can repeat an element interchanging the pair but in $\ker\chi$, which forces the larger bound for $b_\chi=0$. Faithfulness of $\Gamma$ now gives $E=C_2$. All forms together separate $U$ and their directions fill a subspace of dimension $t$ by Lemma~\ref{lem:planes}. Thus $U=\F_3^t$ with inversion, as claimed. All odd-order translations vanish in any elementary abelian $2$-quotient, so its rank is at most one. Comparing $B_t$ and $D_t$ gives the assertions.
\end{proof}

\begin{proof}[Truth values in Theorem~\ref{thm:two}]
For $B\le A$ one has $C_R^A\subseteq C_R^B$. If a rule holds at $A$ but at no tested $B\le A$, the action of $A$ on its counterexamples contradicts Theorem~\ref{thm:boolean}. This proves~\eqref{eq:union}. At the threshold compare the minimizing action with the trivial action of the same degree. Take one predicate false everywhere. Its empty-premise rule is true exactly when there is no common fixed point. The observations therefore agree but the global conclusions differ. Both displayed groups require exactly $t+1$ generators, by the tuple condition and their evident generating lists. This comparison also explains the promise in part~1. Even a trivial action on just one point gives the same truth table as the minimizing action, although their global answers differ.
\end{proof}

\section{A sharp inequality for the subgroup lattice}\label{sec:mass}

For a finite group $A$ put
\[
                  M(A)=\sum_{J\le A}|\mu(J,A)|,
\]
where $\mu$ is the M\"obius function of its subgroup lattice, defined by $\sum_{J\le T\le A}\mu(T,A)=\mathbf{1}_{\{J=A\}}$. We count actual subgroups, including all conjugates. For $r\ge2$ recall $\nu_r=\prod_{i=0}^{r-1}(1+2^i)$. If two actions differ only in their mark at $A$, the difference in the number of points with stabilizer exactly $J$ is $\mu(J,A)$ times the difference at $A$. Section~\ref{sec:counts} turns this observation into a degree bound.

\begin{theorem}[Minimum absolute sum at a given generator number]\label{thm:mass}
For every finite group $A$ with $r=d(A)\ge2$,
\[
             M(A)\ge\nu_r,
       \qquad M(A)=\nu_r\quad\Longleftrightarrow\quad
                          A\text{ is a }2\text{-group}.
\]
If $r\ge3$ and $A$ is not a $2$-group, then $M(A)\ge 2\nu_r$. For perfect groups (those with $[A,A]=A$), $M(A)>2\nu_r$ at $r=2$ and $M(A)>4\nu_r$ at $r\ge3$.
\end{theorem}

\subsection{Quotient intervals and a doubling argument}

If $K\trianglelefteq A$, the subgroups containing $K$ alone contribute $M(A/K)$. For the standard lattice facts used here see~\cite{HIO}. For a proper subgroup $B<A$ and every $T\le B$ we also have
\begin{equation}\label{eq:intersect}
                 \sum_{J\le A:\,J\cap B=T}\mu(J,A)=0.
\end{equation}
Indeed the sum over intersections containing $U\le B$ is $\sum_{J\ge U}\mu(J,A)=0$, so inversion on $B$ proves the identity. If $B$ supplements $K$, meaning $BK=A$, the intersections $J\cap B$ for $J\ge K$ are distinct, as $J=K(J\cap B)$. Each such term must be cancelled in a separate fibre of~\eqref{eq:intersect}. Consequently
\begin{equation}\label{eq:double}
       K\not\le\Phi(A)\quad\Longrightarrow\quad M(A)\ge 2M(A/K),
\end{equation}
by choosing a maximal subgroup missing $K$. Here $\Phi(A)$ is the intersection of all maximal subgroups. If $K\le\Phi(A)$ then $M(A)=M(A/K)$. In fact $\mu(J,A)=0$ whenever $J$ lies strictly below the intersection of its maximal overgroups. This follows by downward induction, since all strictly larger subgroups with nonzero coefficient then contain that intersection, whose upper sum is zero.

For a $p$-group the Frattini quotient is $\F_p^r$, with $r=d(A)$. The M\"obius value in codimension $c$ is $(-1)^c p^{\binom c2}$. The finite binomial identity gives
\begin{equation}\label{eq:primary}
 M(A)=\sum_{c=0}^r \genfrac{[}{]}{0pt}{}{r}{c}_p p^{\binom c2}
           =\prod_{i=0}^{r-1}(1+p^i),
\end{equation}
with Gaussian binomial coefficients. In particular all $2$-groups give equality. If a group has a $p$-group quotient by a subgroup of $\Phi(A)$, it is itself a $p$-group. A Sylow $p$-subgroup surjects onto the quotient and no proper subgroup supplemented by $\Phi(A)$ can generate $A$.

\emph{The case $r=2$.} A noncyclic group has at least three maximal subgroups. Otherwise it is a union of at most two proper subgroups. All maximal subgroups contribute $-1$, and the total signed sum is zero. Thus $M(A)\ge6$. At equality there are just three maximal subgroups. A nonnormal one has at least three conjugates and these cannot cover $A$, since they share the identity and their number equals their index. Thus all are normal. Their quotients have prime orders, so $A/\Phi(A)$ is abelian and is a product of elementary abelian groups. It still needs two generators. A primary component of rank at least two gives at least $p+1$ maximal subgroups on its own, forcing just the rank-two binary quotient. If $r=2$ and $A$ is perfect, every maximal subgroup is nonnormal and has index at least five, since $S_4$ is solvable. There must be at least two classes of maximal subgroups, so $M(A)\ge20>2\nu_2$.

\subsection{The generation theorems used in the proof}

Let $r\ge3$. Choose a quotient $Q$ of $A$ of smallest order with $d(Q)=r$. If $Q$ is abelian, minimality forces $Q=\F_p^r$ for some prime $p$, since some primary component has rank $r$. This is also the central case of the display below with $L=N=C_p$. Otherwise the crown theorem of Dalla Volta and Lucchini~\cite[Theorem~1.4]{DVL} gives
\begin{equation}\label{eq:crown}
 Q\simeq L_k=\{(x_1,\ldots,x_k)\in L^k:
                      x_1N=\cdots=x_kN\},\qquad k\ge2,
\end{equation}
where $L$ has a unique minimal normal subgroup $N$, complemented if abelian. The projection to $L$ is a proper quotient, so $d(L)\le r-1$. We use the generation bounds in~\cite{DVL,Detomi,DLR,Tracey}. See in particular \cite[Theorems 2.1--2.3 and Lemma 4.2]{Tracey} for the statements together.
\begin{enumerate}
\item For abelian $N$, $d(L_k)\le\max\{d(L),k+1\}$, so $k\ge r-1$.
\item For nonabelian $N=S^a$ with $S$ nonabelian simple,
\begin{equation}\label{eq:k}
                k>\tfrac12|N|^{r-3}.
\end{equation}

This is the estimate in Nikolov~\cite[Section~2.7.1, (2.8)]{Nikolov}. We recall its derivation to specify the group-theoretic input. For $u=r-1\ge d(L)$ write $P_{L,N}(u)$ for the probability of generating $L$ by $u$ independent uniform elements conditional on generation modulo $N$. Let $C$ be the preimage in $\Aut(N)$ of the centralizer in $\Out(N)$ of the outer action of $L/N$. The crown criterion gives $d(L_k)\le u$ whenever $k\le P_{L,N}(u)|N|^u/|C|$. Here $P_{L,N}(u)\ge 1/2$ and $|C|\le a|N|\,|\Out(S)|$ by the cited results. The simple group $S$ has a generating pair~\cite[Theorem~1.3]{DVL}, so each automorphism is determined by the images of that pair. Therefore $|\Aut(S)|\le |S|^2$, and $a|\Out(S)|\le a|S|\le |S|^a=|N|$. Since $d(L_k)>u$, this proves~\eqref{eq:k}.
\end{enumerate}
These generation results use the classification of finite simple groups. The argument below needs only the stated bounds and the form of the quotient in~\eqref{eq:crown}.

\subsection{Large intervals in the critical quotient}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:mass}]
It suffices to bound $M(Q)$, with~\eqref{eq:double} available when the kernel lies outside $\Phi(A)$.

\emph{Central abelian case.} If $N$ is central, its complement is normal and so is trivial by uniqueness of $N$. Then $Q=\F_p^r$. For $p\ge3$ the ratio of~\eqref{eq:primary} to $\nu_r$ is at least $(4\cdot10)/(3\cdot5)>2$ for $r\ge3$. For $p=2$ either $A$ is a $2$-group or~\eqref{eq:double} gives $M(A)\ge2\nu_r$. No such quotient is perfect.

\emph{Noncentral abelian case.} Write $Q=V^k\rtimes H$ with $V=N$ a nontrivial irreducible $H$-module, $H$ the complement in $L$, $b=|V|$ and $q=|\operatorname{End}_H(V)|$. The action of $H$ is faithful, since its kernel would be normal in $L$ and disjoint from $N$. By Schur's lemma and the finite division ring theorem the endomorphisms form a field. Submodules of $V^k$ form the subspace lattice of $\F_q^k$ under $W\mapsto\operatorname{Hom}_H(V,W)$. Indeed a direct sum of simple modules is semisimple, and the images of the maps in this space span $W$.

For a submodule $W$ of multiplicity $k-c$, the overgroups of $WH$ correspond to the submodules containing $W$, so
\[
                    \mu(WH,Q)=(-1)^c q^{\binom c2}.
\]

There are $b^c$ distinct conjugates of $WH$ by $V^k$, since $(V^k/W)^H=0$. Put $D=V^k$. For \emph{any} supplement $J$ of $D$ with $J\cap D=W$, the interval $[J,Q]$ is also the submodule interval above $W$. Indeed $T\ge J$ corresponds to $T\cap D$ by $T=J(T\cap D)$, and $J$ acts on $D$ through all of $H$. Thus every supplement in the same intersection class has the same signed coefficient. By~\eqref{eq:intersect} with $B=D$, the remaining terms in that class have at least as much absolute mass. Summing over $W$ gives
\begin{equation}\label{eq:abelmass}
    M(Q)\ge 2\sum_{c=0}^k\genfrac{[}{]}{0pt}{}{k}{c}_q b^c q^{\binom c2}
             =2\prod_{i=0}^{k-1}(1+bq^i).
\end{equation}
The nontrivial action implies $b\ge3$. If $b=3$ then $q=3$, and the first two factors of the product give $40$. For $b\ge4$ they give at least $45$. Both exceed $\nu_3=30$. At $i\ge2$ each further factor is at least $1+2^{i+1}$, since $q=3$ if $b=3$. As $k\ge r-1$, this proves $M(Q)>2\nu_r$. If $A$ is perfect then $H$ is perfect, so $b\ge8$ since the automorphism groups of elementary abelian groups of smaller orders are solvable. The first two factors now give at least $153>2\nu_3$, whence $M(Q)>4\nu_r$.

\emph{Nonabelian case.}
For $2\le j\le k$ the kernel of $L_j\to L_{j-1}$ forgetting the last coordinate is supplemented by the proper subgroup $x_j=x_1$. Repeated use of~\eqref{eq:double} gives
\[
                 M(Q)\ge 2^{k-1} M(L)\ge 2^k .
\]
For $r\ge4$, inequality~\eqref{eq:k} implies $k>\frac12\,60^{r-3}>2+r(r+1)/2$, by induction starting at four. Since $\nu_r\le 2^{r(r+1)/2}$, the desired strict bound follows.

For $r=3$, work in the quotient $L_2$. The diagonal copy of $L$ is maximal. Any larger subgroup has nontrivial intersection with the last copy of $N$ by projection onto the first coordinate, and that intersection is $L$-normal, hence all of $N$. Conjugation by this copy gives $|N|$ distinct diagonals since $Z(N)=1$. A maximal subgroup pulled back from the first coordinate is distinct from them. These negative coefficients alone imply $M(Q)\ge2(|N|+1)\ge122>4\nu_3$.
\end{proof}

\subsection{Equality in the second bound}

\begin{proposition}\label{prop:gap}
For $r=d(A)\ge3$ one has $M(A)=2\nu_r$ if and only if
\[
               A/\Phi(A)\simeq \F_2^r\times C_p
                  \qquad\text{for some odd prime }p .
\]
\end{proposition}
\begin{proof}
We can factor out $\Phi(A)$ without changing $d(A)$ or $M(A)$, since a generating set modulo $\Phi(A)$ generates $A$. Suppose equality holds and $\Phi(A)=1$. The strict estimates just proved leave only a quotient $A/K=\F_2^r$. Here $K\ne1$. Choose a maximal subgroup $B$ with $BK=A$. Equality holds in~\eqref{eq:double}. In the proof of doubling, each intersection class without a representative above $K$ must have zero absolute mass. In each represented class all other nonzero terms have sign opposite to that of the representative, and a zero representative leaves no other nonzero terms. In particular, every subgroup with nonzero coefficient contains $B\cap K$. Every maximal subgroup has coefficient $-1$. Consequently $B\cap K\le\Phi(A)=1$ and $B\simeq\F_2^r$.

Maximality of $B$ precludes a nontrivial proper $B$-invariant subgroup of $K$. The number of Sylow $2$-subgroups of $K$ is odd, so one is $B$-invariant. It must be trivial, since otherwise $A$ would be a $2$-group. Thus $K$ has odd order. For any $p\mid |K|$ the same argument shows that $K$ is a $p$-group. Its central elements killed by $p$ form a nonzero characteristic subgroup, so $K$ is elementary abelian. The commuting involutions of $B$ diagonalize simultaneously over $\F_p$. This forces $K=C_p$.

If the action is nontrivial, for $1\ne x\in K$ the group $T=B\cap xBx^{-1}=C_B(x)$ has index two in $B$. Then $KT$ and $xBx^{-1}$ are maximal subgroups and both meet $B$ in $T$. The first contains $K$ and both coefficients are $-1$, contradicting the sign condition. Thus $A$ is the claimed direct product. Conversely the subgroup lattice of that product is the product of the two lattices by coprimality, so the absolute sums multiply to $2\nu_r$.
\end{proof}

\section{Reconstruction from fixed-point counts}\label{sec:counts}
For a finite $G$-set $X$ the marks $|X^J|$ are the sums, over $T\ge J$, of the numbers of points with stabilizer exactly $T$. Subgroup inversion therefore recovers the latter numbers. Dividing the count for $T$ by $[N_G(T):T]$ gives the multiplicity of $G/T$, since exactly that many cosets have stabilizer $T$. We use one representative of each conjugacy class for these multiplicities. Thus agreement of all marks is equivalent to isomorphism.

Call $A$ a discrepancy for two actions if their marks at $A$ differ.

\subsection{From a minimal discrepancy to a sharp degree}

A subgroup of a $d$-generated group may require more generators. We minimize by inclusion among \emph{all} discrepancies. The resulting generator number can rise, but the bound of Theorem~\ref{thm:mass} rises with it.

\begin{theorem}[Fixed-point counts, with a gap above the minimum]\label{thm:count}
Fix $d\ge2$. Suppose two finite $G$-sets $X_0,X_1$ have equal marks on every subgroup generated by fewer than $d$ elements, but have different marks on some subgroup. Write $n=|X_0|=|X_1|$. Then $n\ge\nu_d$. Equality is attained for every $d$.

Suppose $n=\nu_d$, or $d\ge3$ and $n\le2\nu_d$. Every inclusion-minimal discrepancy $A$ is a $2$-group with $d(A)=d$. Restrict to $A$ and cancel common orbits. Up to interchange the residual pair is obtained by inflating the following pair from $E=A/\Phi(A)\simeq\F_2^d$, with the additional option of doubling both sides when $n=2\nu_d$. For every subspace $U\le E$ of codimension $c$, put
\begin{equation}\label{eq:extreme}
            2^{1+\binom c2-c}\ \text{copies of }E/U
       \quad\text{on side }c\bmod 2.
\end{equation}
At $n=\nu_d$ no common orbit is present. If the joint action is faithful, $A$ itself is elementary abelian at $n=\nu_d$.
\end{theorem}
\begin{proof}
Choose such an $A$, put $r=d(A)\ge d$, and interchange sides to make $\Delta=|X_0^A|-|X_1^A|>0$. For each actual $J\le A$ let $u_i(J)$ be the number of points of $X_i$ with stabilizer exactly $J$ in $A$. By minimality the upper sums of $u_0-u_1$ vanish everywhere below $A$. Inverting and summing absolute values gives
\begin{equation}\label{eq:massbound}
 u_0(J)-u_1(J)=\Delta\mu(J,A),\qquad
 n=\frac{\Delta}{2}M(A)+\sum_{J\le A}\min\{u_0(J),u_1(J)\}.
\end{equation}
The last sum in~\eqref{eq:massbound} is exactly the degree of the common orbits with multiplicity. Each orbit of type $A/J$ contributes $[N_A(J):J]$ points with stabilizer $J$ and similarly for every conjugate. This is the point-count version of the classical primitive idempotent formula in the rational Burnside ring~\cite{Gluck,Bouc}.

For the same identity after cancellation and the following prime divisibility argument, see Ganz~\cite[Lemma~7.3]{Ganz}. If $A$ is not perfect, it has a normal subgroup $J$ of prime index $p$. Both $u_i(J)$ are multiples of $p$ and $\mu(J,A)=-1$, so $p\mid\Delta$ for every such $p$. In particular $\Delta\ge2$. For perfect $A$ use the stronger bounds in Theorem~\ref{thm:mass} with $\Delta\ge1$. This proves $n\ge\nu_r\ge\nu_d$.

If $n=\nu_d$, or $d\ge3$ and $n\le2\nu_d$, then $r=d$, since $\nu_{d+1}=(1+2^d)\nu_d$. The perfect case is excluded. For $n=\nu_d$ equality forces $A$ to be a $2$-group. For $d\ge3$ and $n\le2\nu_d$ a non-$2$-group could only have $M(A)=2\nu_d$ and $\Delta=2$. Proposition~\ref{prop:gap} would give an odd prime quotient, contradicting the divisibility just proved.

Now $\Delta$ is even. It is two, with four also possible at $n=2\nu_d$. Only stabilizers containing $\Phi(A)$ survive cancellation. For a subspace of codimension $c$ the absolute difference is $\Delta\,2^{\binom c2}$ points, each orbit contributing $2^c$. This proves the description. At $n=\nu_d$ no common orbit can occur, and $\Phi(A)$ acts trivially on both sets, giving the faithfulness assertion.

Conversely, construct~\eqref{eq:extreme} over $E=\F_2^d$. All multiplicities are integers since $1+\binom c2-c=(c-1)(c-2)/2\ge0$. The mark difference at $B\le E$ is $2\sum_{U\ge B}\mu(U,E)$, equal to zero except at $E$, where it is two. Both sides have size $\nu_d$ by~\eqref{eq:primary} and cancellation of the signed sum. Doubling the construction realizes the two-copy case at $2\nu_d$. The odd side has no global fixed point. On any proper subgroup all marks agree, so the restricted actions are isomorphic by subgroup inversion.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{thm:two}]
Apply Theorem~\ref{thm:count} to any two candidates for one counterexample set. If all marks agree, inversion gives all orbit multiplicities. For sharpness use the two actions in~\eqref{eq:extreme} with a single everywhere false predicate. The empty-premise implication holds at $E$ in exactly one system.
\end{proof}

\begin{example}[The first difference after observing pairs]\label{ex:thirty}
In $E=\F_2^3$ take two fixed points and one copy of $E/U$ for each of the seven lines on one side. Take one copy of $E/U$ for each of the seven planes and two regular orbits on the other. Both sides have $30$ points. Each nonidentity element fixes six points on each side, and two independent elements fix two together. A basis fixes two points on the first side and none on the second. Thus even seeing the full action after restriction to each plane leaves the global implication undecided. For at most $29$ points the pair counts suffice.
\end{example}

\subsection{Recovering the labelled objects}

A \emph{proper profile} is a subset of $\mathcal P$ missing at least one predicate. It suffices to bound the number of objects with each proper profile separately, even if a single rule has many more counterexamples. One can also reduce the list of rules tested at each subgroup.

\begin{corollary}\label{cor:profiles}
Fix a choice $P_T\in\mathcal P\setminus T$ for each $T\subsetneq\mathcal P$. Suppose every class $X_T=\{x:\sigma(x)=T\}$ with $T\subsetneq\mathcal P$ has size less than $\nu_d$. The counts for just the $2^{|\mathcal P|}-1$ rules $T\Rightarrow P_T$ at subgroups generated by fewer than $d$ elements determine the labelled $G$-set $X\setminus X_{\mathcal P}$ up to isomorphism, and hence all closures. The bound on each proper class is sharp.
\end{corollary}
\begin{proof}
At each tested $B$ one has
\[
      |X_T^B|=m_{T\Rightarrow P_T}(B)-
              \sum_{\substack{T\subsetneq U\subseteq\mathcal P\\ P_T\notin U}} |X_U^B| .
\]
Descending by $|T|$ determines all these marks. Apply Theorem~\ref{thm:count} to each class and take their disjoint union with its labels. The full profile never witnesses a failure and may carry any additional action. For sharpness use one everywhere false predicate as in Theorem~\ref{thm:two}.
\end{proof}

\section{The joint image at the counting threshold}\label{sec:global}
The \emph{joint image} is the image of $G$ in $\operatorname{Sym}(X_0)\times\operatorname{Sym}(X_1)$. A minimal discrepancy need not be all of this image. We now determine the whole image at the first possible degree. For $d\ge3$ the discrepancy exhausts it. At $d=2$ an extension of index two is also possible.

\begin{theorem}[Global rigidity at the first ambiguous degree]\label{thm:global}
Suppose $d\ge3$ and two nonisomorphic $G$-sets of size $\nu_d$ have equal marks on all subgroups generated by fewer than $d$ elements. Then the quotient of $G$ by the intersection of the two kernels is $\F_2^d$. Up to interchange, the two actions are exactly~\eqref{eq:extreme} pulled back along the same quotient map.

Consequently a specified group admits such a pair if and only if it surjects onto $\F_2^d$. Neither action can be transitive.
\end{theorem}
\begin{proof}
Pass to the joint image, again denoted by $G$. The mark hypothesis descends by lifting generators. Theorem~\ref{thm:count} supplies a subgroup $E=\F_2^d$ with precisely the two indicated restrictions, denoted by $X$ on the even side and $Y$ on the odd side. Write $P=X^E$, a pair of points. For every hyperplane $F<E$,
\[
                X^F=P,\qquad Y^F=Q_F,
\]
where $Q_F$ is the unique orbit of type $E/F$. All the $Q_F$ are disjoint. For a subspace $U$ of codimension two, $X^U$ consists of $P$ and one regular $E/U$-orbit, while $Y^U$ consists of the three $Q_F$ with $F\supset U$.

\emph{The centralizer is $E$.} This step and the description of the restrictions above also work for $d=2$.
Take $g\in C_G(E)$ and fix such a $U$. For every $e\in E$, $ge$ fixes equally many points on $X^U$ and $Y^U$, by testing $\langle U,ge\rangle$. Average over $e$. On $Y^U$ the mean is three, one for each invariant pair. On $X^U$ it is $|P^g|+1$, so $g$ fixes $P$ pointwise. On the regular orbit $g$ is a translation. We may thus choose $e$ so that $ge$ fixes all six points on $X^U$, hence also on $Y^U$.

For $\lambda\in E^*\setminus\{0\}$ let $\epsilon(\lambda)$ be the bit indicating whether $g$ swaps $Q_{\ker\lambda}$, and put $\epsilon(0)=0$. The preceding choice gives $\epsilon(\lambda)=\lambda(e)$ simultaneously on the plane $U^\perp$. Thus $\epsilon$ is linear on every plane and hence linear. After multiplying $g$ by a single element of $E$ we may assume it fixes all the pairs pointwise.

Descending on $\dim T$, suppose $g$ fixes pointwise all $X^J,Y^J$ for $J>T$. For $\dim T\le d-2$ the two sets $X^T,Y^T$ have equal size and $g$ fixes equally many points on them, by testing $\langle T,g\rangle$. Only one side can have points of exact stabilizer $T$ in $E$, by the parity in~\eqref{eq:extreme}. The other side is already pointwise fixed, so both are. At $T=0$ joint faithfulness finishes the centralizer assertion.

\emph{The normalizer is $E$.} Here we use $d\ge3$.
If $g\in N_G(E)$ preserves a hyperplane $F$, it must centralize $F$. Otherwise some $v\in F$ and its conjugate by $g$ are independent. Complete $v,gvg^{-1}$ to a basis of $F$. Keep $g$ and all basis vectors except $gvg^{-1}$. This shows that $\langle F,g\rangle$ needs at most $d-1$ generators. The same holds for $\langle F,ge\rangle$ for any $e\notin F$. The two tests have identical answers on $X$, since $e$ fixes $P$. On $Y$ one count is zero and the other is two, since $e$ interchanges the two points of $Q_F$. This contradicts equality of the marks.

No nonidentity automorphism of $E$ of two-power order induced by the normalizer is possible. Such an automorphism $\alpha$ is unipotent. It preserves every hyperplane containing $(\alpha-1)E$, so fixes each pointwise by the preceding paragraph. This forces $\operatorname{rank}(\alpha-1)\le1$. In rank one there are at least two such hyperplanes since $d\ge3$, and they span $E$. It follows that $N_G(E)/E$ has odd order. In particular $E$ is Sylow, since a proper subgroup of a finite $2$-group is strictly contained in its normalizer.

Now the normalizer fixes $P$ pointwise, as its action on $P$ factors through an odd-order group. Any nonidentity induced automorphism $\alpha$ has odd order and cannot preserve a hyperplane. Indeed if it did, it would fix that hyperplane pointwise and act trivially on the one-dimensional quotient, giving order at most two. Therefore $E$ as a module for $\langle\alpha\rangle$ is a direct sum of irreducibles of dimension at least two, by semisimplicity over $\F_2$. Taking a lift $g$ and one vector from each summand generates $\langle E,g\rangle$ with at most $1+\lfloor d/2\rfloor\le d-1$ elements. This group fixes $P$ and has no fixed point on $Y$, a contradiction. The centralizer assertion now gives $N_G(E)=E$.

\emph{The normal odd-order complement is trivial.} Burnside's normal complement theorem yields $G=K\rtimes E$ with $K$ of odd order. For completeness, take representatives $r_i$ of the cosets $G/E$ and form the transfer $g\mapsto\prod_i r_{gi}^{-1}g r_i$ to the abelian group $E$. This is a homomorphism by reindexing. If $v=xux^{-1}$ with $u,v\in E$, then $E$ and $xEx^{-1}$ are Sylow $2$-subgroups of $C_G(v)$. Choose $c\in C_G(v)$ carrying the second to the first by conjugation. Then $cx\in N_G(E)=E$ and $v=(cx)u(cx)^{-1}=u$. Thus for $u\ne1$ each fixed coset contributes $u$ and each two-cycle contributes one. There are an odd number of fixed cosets, so transfer restricts to the identity on $E$. Take its kernel for $K$.

If $K\ne1$, choose a prime $p\mid |K|$. There is an $E$-invariant Sylow $p$-subgroup of $K$, since their number is odd. The elements of its centre killed by $p$ form a nonzero vector space over $\F_p$. Commuting involutions are simultaneously diagonalizable there. Thus $E$ normalizes a cyclic group $C$ of order $p$, acting on it by signs.

Consider a free $C$-orbit on either side and its setwise stabilizer $T\le E$. Because $E$ normalizes $C$, any element of $E$ fixing a point of this orbit belongs to $T$. Identify the orbit with $\F_p$ so that $C$ acts by translations. Then $T$ acts by affine maps with slopes $\pm1$. If a reflection occurs, the image has order two, since a $2$-group contains no nontrivial translation. The reflection has one fixed point and all remaining points have stabilizer of index two in $T$. This would give two exact $E$-stabilizers of opposite codimension parity on the same side, which is impossible. Hence $T$ acts trivially on the orbit. Its $E$-translates together form $p$ copies of $E/T$.

The points moved by $C$ on each side therefore have orbit multiplicities divisible by $p$. They cannot have stabilizer $E$ or a hyperplane, since those multiplicities in the full actions are at most two. For $\dim T\le d-2$ these moved sets have equal marks at $T$, by subtracting the marks at $\langle T,C\rangle$ from those at $T$. Their remaining marks are all zero. Inversion makes the moved sets isomorphic, and the disjoint stabilizer parities force both to be empty. Joint faithfulness rules out $C$, proving $G=E$. The converse follows from~\eqref{eq:extreme} by inflation.
\end{proof}

\subsection{The two types of pairs in degree six}

\begin{proposition}\label{prop:six}
Let $X,Y$ be nonisomorphic $G$-sets of size six with equal marks on every cyclic subgroup of $G$. Then the possible joint images are $\F_2^2$ and the dihedral group $D_8$ of order eight. After passage to the joint image, the former gives~\eqref{eq:extreme} with $d=2$. In the latter let $I,J$ represent the two conjugacy classes of reflection subgroups, and let $Z$ be the centre. The actions, up to interchange, are
\begin{equation}\label{eq:dihedral}
                G/I\ \sqcup\ G/JZ,\qquad
                G/J\ \sqcup\ G/IZ \qquad (G=D_8).
\end{equation}
\end{proposition}
\begin{proof}
These are the classical Klein-four and dihedral relations (see Bartel and Dokchitser~\cite[Theorem~5.3]{BD}). In~\eqref{eq:dihedral} the numbers of fixed points are six at the identity, two at each involution and zero at each element of order four. The two four-point orbits are nonisomorphic.

Pass to the joint image $G$. Both actions are faithful since both kernels consist of the elements with mark six. Theorem~\ref{thm:count} supplies $E=\F_2^2$ with orbit sizes $4+1+1$ on $X$ and $2+2+2$ on $Y$. The centralizer argument above with $U=0$ gives $C_G(E)=E$. The numbers of $G$-orbits agree by averaging the singleton marks. The transitive case is excluded by Lin, Shinder and Zimmermann~\cite[Proposition~2.5]{LSZ}. If there are three orbits, the faithful action on $Y$ embeds $G$ into $C_2^3$, so $G=C_G(E)=E$.

With two orbits, $Y$ has sizes $4+2$. The option $5+1$ on $X$ would force $5\mid |G|$, impossible by faithfulness on $Y$. Thus both have sizes $4+2$. On either side the kernel on the four-point orbit is central since it acts only on two points. Hence it lies in $E$ and is trivial, as $E$ is faithful on each four-point orbit. On $X$ it is regular for $E$, and on $Y$ the two pairs have distinct kernels. The action on the four letters of $X$ identifies $G$ with a subgroup of $S_4$ containing its normal regular Klein four $E$. An element of order three would permute the three hyperplanes of $E$ cyclically, fixing no point on $Y$ but both points of $P$ on $X$. Thus $G$ is a $2$-group properly containing $E$, necessarily $D_8$.

The two four-point actions have reflection stabilizers. Isomorphic four-point actions would leave identical characters on the remaining pairs, contrary to their different restrictions to $E$. Thus the two reflection classes occur. A generator of $I$ fixes two points in $G/I$ and none in $G/J$, forcing it to fix the other side's pair and interchange its own. The same holds with $I,J$ exchanged. This forces~\eqref{eq:dihedral}.
\end{proof}

For $D_8$ neither side has a global fixed point, but $IZ$ fixes two points on the second side and none on the first. The difference in implications occurs at a proper subgroup.

For every $d\ge2$ a given group admits nonisomorphic actions of degree $\nu_d$ with matching marks through arity $d-1$ if and only if it has a quotient $\F_2^d$. Indeed $D_8/Z\simeq\F_2^2$.

\section{Completing a table of marks}\label{sec:complete}

The universal bounds optimize over the group as well as the action. Suppose instead that the group $A\ne1$ is given and every proper subgroup has already been observed. For a single rule write $Y$ for its counterexamples, and put
\[
 b(A)=\sum_{[H]\ {\rm maximal}} [A:H],\qquad
 \delta(A)=\prod_{p\mid |A/[A,A]|}p,\qquad
 h(A)=\tfrac12\delta(A)M(A).
\]
The sum takes one representative per conjugacy class of maximal proper subgroups. An empty prime product is one. The existence minimum $b(A)$ below is precisely the minimality of the $m$-universal action proved by Cameron, Lucchini and Roney-Dougal~\cite[Lemma~2.25]{CLR}. The integer $\delta(A)$ is the classical conductor of the top primitive idempotent of the Burnside algebra~\cite{Nicolson,KT,DV}. We include the short integrality argument to explain how to compute all possible answers.

\begin{proposition}[Completing the mark of the whole group]\label{prop:complete}
Consider pairs of equally large $A$-sets which agree on all proper subgroups in the chosen observation model but differ in the existence of a global fixed point. The minimum common size is $b(A)$ for nonemptiness observations and $h(A)$ for counts.

More precisely, suppose the counts $m(J)$ for $J<A$ arise from \emph{one} finite $A$-set. Set $m_x(A)=x$ and $m_x(J)=m(J)$ otherwise. All possible values of $|Y^A|$ are the integers $x$ in one residue class modulo $\delta(A)$ in the closed interval cut out by
\begin{equation}\label{eq:fibre}
             \sum_{J\le T\le A}\mu(J,T)m_x(T)\ge0
                         \qquad(J\le A).
\end{equation}
Each such $x$ determines exactly one isomorphism class. Consecutive choices exchange two collections of orbits of degree $h(A)$ each.
\end{proposition}
\begin{proof}
A global fixed point makes every proper fixed set nonempty. To reproduce these answers with no global fixed point, each maximal subgroup must stabilize a point and must be its exact stabilizer. One coset orbit per conjugacy class is necessary and sufficient. Compare with the trivial action of the same size.

For counts the left side of~\eqref{eq:fibre} is the number of points of exact stabilizer $J$. Dividing by $[N_A(J):J]$ gives the required orbit multiplicity. We need these quotients to be integers as well as nonnegative. The interval is bounded by $0\le x\le m(1)$, since all the exact counts are nonnegative and sum to $m(1)$.

Recall that an integer class function $f$ on subgroups gives the marks of an integral linear combination of orbits if and only if
\[
 \sum_{aJ\in N_A(J)/J} f(\langle J,a\rangle)
               \equiv0\pmod{[N_A(J):J]}\qquad(J\le A).
\]
Necessity follows by counting orbits of $N_A(J)/J$ on the $J$-fixed set. For sufficiency, choose a subgroup $J$ maximal under inclusion with nonzero $f(J)$. Only the identity coset can contribute at $J$, so one can subtract $f(J)/[N_A(J):J]$ copies of $A/J$ and continue in descending order.

For two completions differing by $z$ at $A$ alone, the only nonzero contributions to the difference of these congruences occur for $J$ normal with $A/J$ cyclic, say of order $l$. The condition is $l\mid z\varphi(l)$. Taking prime quotients forces every prime in $\delta(A)$ to divide $z$. Conversely this suffices since $l/\prod_{p\mid l}p$ divides $\varphi(l)$. Thus the congruences determine one residue class for realizable data. For each $p\mid\delta(A)$ choose one normal subgroup $J_p$ of index $p$. The action of $A/J_p$ on $Y^{J_p}$ gives $x\equiv m(J_p)\pmod p$. These congruences already specify the class by the Chinese remainder theorem.

For a step of $\delta(A)$ the signed exact counts are $\delta(A)\mu(J,A)$. Splitting the integral orbit multiplicities into positive and negative parts gives two actions of equal degree $h(A)$ by~\eqref{eq:massbound}. The positive part has $\delta(A)$ global fixed points and the negative part none. Every larger nonzero step costs at least as much. This proves sharpness.
\end{proof}

\paragraph{Checking consistency.}
For arbitrary proposed data first require conjugacy invariance. Compute the residue from the $J_p$ above and check all the displayed normalizer congruences at one representative of that residue. The difference calculation shows that either every integer in the class passes or none does. Finally intersect with~\eqref{eq:fibre}. Separate realizability on the proper subgroups is insufficient. On $A=C_2^2$ take $m(1)=2$ and zero at each subgroup of order two. Each such subgroup can act freely on a pair. The inequalities force $x=0$, compatible with the prime-index residue. But the exact count at the trivial subgroup is two, which cannot be a union of regular orbits of size four.

\paragraph{A worked completion.}
For instance $S_3$ gives $(b,h)=(5,8)$, while $\F_2^2$ gives $(6,6)$. The two universal minima at $t=1$ thus come from different groups. For $\F_2^3$ the pair is $(14,30)$. To see how the last count threshold arises, take the data of Example~\ref{ex:thirty}. The known marks in dimensions $0,1,2$ are $30,6,2$ respectively. Put $x=m(E)$. Inversion gives the following point counts \emph{per subgroup} $J$.
\begin{center}
\begin{tabular}{@{}lrrrr@{}}
\toprule
$\dim J$ & $3$ & $2$ & $1$ & $0$\\
\midrule
Points of exact stabilizer $J$ & $x$ & $2-x$ & $2x$ & $16-8x$\\
Required divisor & $1$ & $2$ & $4$ & $8$\\
\bottomrule
\end{tabular}
\end{center}
Nonnegativity leaves $[0,2]$. Divisibility eliminates $x=1$, leaving precisely $0$ and $2$.

Proposition~\ref{prop:complete} also gives a reconstruction procedure in Theorem~\ref{thm:two}. Visit unobserved subgroups in increasing order of size. At each step all proper marks are known, and $h(A)\ge\nu_{d(A)}$ for $d(A)\ge2$ by Theorem~\ref{thm:count} applied to the two parts of the top idempotent. Thus below the uniform threshold exactly one value survives. Larger systems can also be recovered whenever the successive intervals each admit just one value. This procedure uses the subgroup lattice and does not require enumerating candidate actions.

\section{Consequences for permutations, partial moves and roots}\label{sec:applications}

\subsection{Simultaneous conjugacy of permutations}

Call homomorphisms $\rho_0,\rho_1:\Gamma\to S_n$ conjugate on $t$-tuples if for each ordered $t$-tuple in $\Gamma$ one permutation conjugates the corresponding images simultaneously. It may depend on the tuple. For $t=1$ this is elementwise conjugacy. Larsen~\cite[Section~0]{Larsen} gives the Klein-four example in $S_6$. For permutations, all single-element fixed counts determine every cycle type by applying inversion to the powers of each element. This is also the condition of linear equivalence of finite sets over $\mathbb C$~\cite{Webster}.

\begin{corollary}[Exact degree for failure of simultaneous conjugacy]\label{cor:symmetric}
Fix $t\ge1$. For every group $\Gamma$, conjugacy on $t$-tuples implies global conjugacy in $S_n$ if $n<\nu_{t+1}$. Equality of common fixed-point counts on all $t$-tuples already suffices. For every $n\ge\nu_{t+1}$ even conjugacy on $t$-tuples can fail to imply global conjugacy. The source can be elementary abelian and the homomorphisms injective. If $t\ge2$ and $n=\nu_{t+1}$, every failure has elementary abelian joint image of rank $t+1$ and the two actions in~\eqref{eq:extreme}.
\end{corollary}
\begin{proof}
Pass to the finite joint image in $S_n\times S_n$. Equal fixed counts give equal marks through $t$, since every tuple in the joint image lifts. Theorem~\ref{thm:count} and inversion give an isomorphism of the two actions, which is the required permutation. Conversely take~\eqref{eq:extreme} with $d=t+1$ and add the same number of fixed points on both sides. Every $t$-tuple lies in a proper subgroup and the restricted actions there are isomorphic. The global marks differ. The odd side contains all hyperplane orbits and the even side all codimension-two orbits, so both kernels are trivial. The last assertion follows from Theorem~\ref{thm:global} in the finite joint image.
\end{proof}

For actions on $n$ letters observed up to simultaneous conjugacy, the exact worst-case tuple length is the least $t\ge1$ with $\nu_{t+1}>n$. For $n\ge6$ individual cycle types alone can be insufficient.

\subsection{Common returns under partial bijections}

Consider a finite set of states with a partial bijection for each letter of a fixed alphabet. Words are unreduced strings of letters and formal inverses, one step per symbol. Reading $a$ then $a^{-1}$ gives the identity only on the domain of $a$. A state returns under a word if all steps are defined and the final state equals the initial state. The empty word acts identically. The observation for a list of words counts the states that return under every word, each time starting afresh at that state. An isomorphism is one bijection intertwining every named move, including its domain of definition.

Reale~\cite[Lemma~2 and Corollary~4]{Reale} gives a word-length reduction and an equivalence of the universal arity problems for partial and total moves. Thus the numerical threshold below follows already by combining that reduction with Corollary~\ref{cor:symmetric}. We give a direct proof that also identifies what can happen at equality.

\begin{theorem}[Partial bijections]\label{thm:partial}
For two systems on $n$ states each with a common alphabet, suppose the common return counts agree on all lists of at most $t$ words of lengths strictly less than $2n^2$, where $n,t\ge1$. If $n<\nu_{t+1}$ the systems are isomorphic. The bound is sharp when the alphabet is allowed to vary, even for permutations. At $n=\nu_{t+1}$ every nonisomorphic pair has each letter either empty on both sides or a permutation on both sides. The group generated by the nonempty letters acts on the two sets as in Theorem~\ref{thm:global} or Proposition~\ref{prop:six}. At least $t+1$ such letters are necessary for failure at equality, and $t+1$ suffice.
\end{theorem}
\begin{proof}
Use the disjoint union of the two state sets $X,Y$. The partial permutation matrices of words are block diagonal. The spans over $\Q$ of matrices of words of length at most $j$ start in dimension one, have dimension at most $2n^2$, and stabilize permanently at the first equality of successive spans by multiplication by letters and inverses. The difference of common return counts is multilinear in the matrices, being a signed sum of products of diagonal entries. Thus the hypotheses extend to all lengths.

Let $\mathcal D$ be the finite collection of domains of words, including the whole set. Each partial identity on $D\in\mathcal D$ is a word, by running a word and then its inverse. Hence $\mathcal D$ is closed under intersections. The words with domain and image both $D$ induce a permutation group $H_D$ on $D$. Its identity gives $|D\cap X|=|D\cap Y|$, and its tuples have matching fixed-point counts there.

Each state lies in a least domain. A word carrying a state $x$ to $y$ carries its least domain bijectively onto the least domain of $y$. Indeed the image of a contained domain is a domain by restriction and inversion, and the inverse word gives the reverse inclusion. Write $D^\circ$ for the states with least domain $D$.

Match the sets $D^\circ$ in order of increasing $|D|$. Assume the matching on smaller domains intertwines every applicable word. For $|D\cap X|<\nu_{t+1}$ the two $H_D$-actions on $D\cap X,D\cap Y$ are isomorphic by Theorem~\ref{thm:count}. Their already matched subsets are invariant and isomorphic. Cancelling their orbit multiplicities leaves isomorphic actions on $D^\circ\cap X,D^\circ\cap Y$. For each class of domains connected by word bijections take a representative $D$ and an equivariant matching $\phi_D$ on its stratum. For a word bijection $w:D\to D'$ transport the matching by
\[
                  \phi_{D'}=w_Y\circ\phi_D\circ w_X^{-1}.
\]
For any other such $v$, the word $v^{-1}\circ w$ acts in $H_D$, so the definition is independent of the choice. A word is defined at a state exactly when its domain contains the least domain of that state. Restriction to this least domain gives one of the transports, so the matching preserves definedness and intertwines the moves. This completes the induction below the threshold.

At equality every proper domain contains fewer than $n$ points per side by the partial identity test. The only possible obstruction is the whole domain. Its group of total words must act nonisomorphically, hence the actions have no common orbit type. Indeed, cancelling a common orbit would leave a smaller nonisomorphic pair with equal tested marks, contradicting Theorem~\ref{thm:count}. The union of smaller domains is an invariant subset already matched on both sides, and must therefore be empty. This proves the characterization. Nonempty letters generate the joint image, which needs $t+1$ generators in either case. For sharpness take the $t+1$ basis elements of $\F_2^{t+1}$ as named moves in~\eqref{eq:extreme}. Every list of at most $t$ words then evaluates inside a proper subgroup.
\end{proof}

For example, Reale~\cite[Theorem~1]{Reale} gives a sufficient five-word guarantee through $8{,}597$ states. Theorem~\ref{thm:partial} shows that the largest universal guarantee with five words is $151{,}469$, with the same strict word-length bound. The next state count admits two systems of permutations that agree even without a length bound.

\subsection{A local-to-global result for roots}

Let $L/K$ be finite Galois with group $G$, and let $f\in K[T]$ be separable and split by $L$. Write $Z_f$ for its geometric root set. The observations below take place over the specified intermediate fields $L^B$. We bound the number of generators of $\operatorname{Gal}(L/L^B)=B$. The field degree $[L^B:K]$ is unrestricted.

\begin{theorem}[Sharp intermediate-field tests]\label{thm:roots}
Let $t\ge1$. The tested fields are $L^B$ for all $B\le G$ with $d(B)\le t$.
\begin{enumerate}
\item If $\deg f<\beta_{t+1}$ and $f$ has a root in every tested field, then $f$ has a root in $K$. Existence over every intermediate field is determined by the same tests.
\item If $f,g$ have degrees less than $\nu_{t+1}$, are separable and split by $L$, and have the same numbers of roots in every tested field, then
\[
                   K[T]/(f)\ \simeq\ K[T]/(g)
                 \qquad\text{as }K\text{-algebras}.
\]
In particular their root counts agree over every extension of $K$.
\item For any two separable polynomials split by $L$, matching observed counts imply equal splitting fields, in every degree. At degree $\nu_{t+1}$, if the algebras are nonisomorphic, the common splitting group is $\F_2^{t+1}$ with root actions~\eqref{eq:extreme}, or, only when $t=1$, it is $D_8$ with actions~\eqref{eq:dihedral}. In either case both polynomials are reducible.
\item Both strict degree bounds are best possible over $\Q$. At the counting threshold one polynomial can have two rational roots and the other none, even though their algebras are isomorphic after scalar extension to each tested field.
\end{enumerate}
\end{theorem}
\begin{proof}
The roots over $L^B$ are exactly $Z_f^B$. Apply Theorem~\ref{thm:boolean} to $G$ or to any $A\le G$, using the tested $B\le A$. For counts apply Theorem~\ref{thm:count}. Each orbit $G/J$ of roots gives the field factor $L^J$ up to $K$-isomorphism. Matching orbits matches the products of fields, as in finite \'etale descent~\cite[Tag 03QR]{Stacks}. Maps from these algebras to any extension field count the roots there.

The test at the trivial subgroup gives the degree. An element of $G$ acts trivially on the roots exactly when its cyclic mark equals that degree. Thus the action kernels coincide, and their fixed fields are the two splitting fields. At the threshold the joint image is the Galois group of this common field over $K$. Apply Theorem~\ref{thm:global} and Proposition~\ref{prop:six}. In both lists each action has more than one orbit.

\needspace{10\baselineskip}
For $d=t+1\ge3$, take $L=\Q(\sqrt{p_1},\ldots,\sqrt{p_d})$ for distinct primes. Its group is $E=\F_2^d$, by independence of the square classes. The polynomial
\[
              \prod_{\varnothing\ne I\subseteq\{1,\ldots,d\}}
                       \left(T^2-\prod_{i\in I}p_i\right)
\]
has one pair of roots per hyperplane orbit, giving the exact degree $\beta_d$. At $d=2$ use $(T^3-2)(T^2+3)$ in the $S_3$ splitting field of $T^3-2$, whose discriminant is $-108$. The two orbits have sizes three and two. In each example a product of the same number of distinct rational linear factors gives identical existence data on the tested fields. This assertion concerns subfields and entails no claim about all ramified primes. For the related question of roots modulo integers see~\cite{Berend}.

For counts use the multiquadratic field for all $d\ge2$. For each orbit $E/U$ of~\eqref{eq:extreme} take a primitive element of $L^U$ and use its minimal polynomial. Translate repeated factors by distinct integers avoiding all previously used roots. The products are separable and have exactly the two required actions. Isomorphism on restriction to every proper subgroup gives the assertion about scalar extension.
\end{proof}

\begin{example}[The dihedral pair over the rationals]\label{ex:d8}
Take $\alpha=\sqrt[4]{2}>0$ and $L=\Q(\alpha,i)$. The extension has degree eight by Eisenstein's criterion and reality of $\Q(\alpha)$. Its group is generated by $r$ sending $\alpha$ to $i\alpha$ and fixing $i$, and complex conjugation $s$. Put $I=\langle s\rangle$, $J=\langle rs\rangle$, $Z=\langle r^2\rangle$. Consider
\[
 f=(T^4-2)(T^2+2),\qquad
 g=(T^4+8)(T^2-2).
\]
The roots $\alpha,i\alpha^2$ of $f$ have stabilizers $I,JZ$. The roots $(1+i)\alpha,\alpha^2$ of $g$ have stabilizers $J,IZ$. Indeed $rs$ fixes $(1+i)\alpha$ and the four powers of $r$ give distinct images. These orbits exhaust both root sets, giving~\eqref{eq:dihedral}. The two counts agree over every cyclic fixed field. Over $L^{IZ}=\Q(\sqrt2)$ they are zero and two, respectively, although neither polynomial has a rational root.
\end{example}

\needspace{10\baselineskip}
\begin{example}[The second family over the rationals]
The second family of Theorem~\ref{thm:boolean} also occurs for every $t$. Choose distinct rational primes $p_1,\ldots,p_t$ different from three, and one vector $a\in\{0,1,2\}^t$ representing each line of $\F_3^t$. Take
\[
           (T^2+T+1)\prod_{[a]}\left(T^3-\prod_{i=1}^t p_i^{a_i}\right).
\]
Its splitting field is $L=\Q(\zeta_3,\sqrt[3]{p_1},\ldots,\sqrt[3]{p_t})$. The coordinate lines give each real cube root or its square. In the latter case square again and divide by $p_i$. Over $\Q(\zeta_3)$ the splitting group acts on the real cube roots by powers of $\zeta_3$. Its image in $\F_3^t$ is full. Otherwise a nonzero linear form vanishing on the image would make a product of those cube roots lie in $\Q(\zeta_3)$. Writing the coefficients of this form as $a_i\in\{0,1,2\}$, the norm of the cube is $\prod_i p_i^{2a_i}$. This would be a rational cube, forcing every $a_i=0$. Complex conjugation acts by inversion, the quadratic factor supplies the pair, and each cubic supplies one hyperplane quotient. Hence the degree is $D_t$. For $t=2$, primes two and five give the four cubics with constant terms $-2,-5,-10,-50$.
\end{example}

\needspace{12\baselineskip}

\section*{Funding}
This work was supported by the National Natural Science Foundation of
China (grant number 12571003).

\section*{AI use declaration}
During the preparation and revision of this manuscript,
generative AI tools were used to assist with literature searches,
comparisons with related work, the development and refinement
of mathematical proof strategies and arguments, construction
of examples, and revision of the exposition.
The author has independently reviewed and verified the
mathematical statements, proofs, and references, and assumes
full responsibility for the content of the manuscript.

\clearpage
\small
\setlength{\bibsep}{6pt}


\begin{thebibliography}{99}

\bibitem{Fixating} G. Ahumada, B. Brighi, N. Chevallier and A. Fruchard,
\href{https://arxiv.org/abs/1901.08895}{Fixating group actions},
arXiv:1901.08895 (2019).

\bibitem{BD} A. Bartel and T. Dokchitser,
\href{https://doi.org/10.4171/JEMS/563}{Brauer relations in finite groups},
\emph{J. Eur. Math. Soc.} \textbf{17} (2015), 2473--2512.

\bibitem{Berend} D. Berend and Y. Bilu,
\href{https://doi.org/10.1090/S0002-9939-96-03210-8}{Polynomials with roots modulo every integer},
\emph{Proc. Amer. Math. Soc.} \textbf{124} (1996), 1663--1671.

\bibitem{BoseBurton} R. C. Bose and R. C. Burton,
\href{https://doi.org/10.1016/S0021-9800(66)80007-8}{A characterization of flat spaces in a finite geometry and the uniqueness of the Hamming and the MacDonald codes},
\emph{J. Combin. Theory} \textbf{1} (1966), 96--104.

\bibitem{Bouc} S. Bouc,
\href{https://doi.org/10.1016/S1570-7954(00)80043-1}{Burnside rings},
in \emph{Handbook of Algebra}, vol.~2, Elsevier, 2000, 739--804.

\bibitem{CLR} P. J. Cameron, A. Lucchini and C. M. Roney-Dougal,
\href{https://doi.org/10.1090/tran/7248}{Generating sets of finite groups},
\emph{Trans. Amer. Math. Soc.} \textbf{370} (2018), 6751--6770.

\bibitem{DVL} F. Dalla Volta and A. Lucchini,
\href{https://doi.org/10.1017/S1446788700001312}{Finite groups that need more generators than any proper quotient},
\emph{J. Austral. Math. Soc. Ser. A} \textbf{64} (1998), 82--91.

\bibitem{Detomi} E. Detomi and A. Lucchini,
\href{https://doi.org/10.1112/jlms/jds076}{Probabilistic generation of finite groups with a unique minimal normal subgroups},
\emph{J. Lond. Math. Soc.} \textbf{87} (2013), 689--706.

\bibitem{DLR} E. Detomi, A. Lucchini and C. M. Roney-Dougal,
\href{https://doi.org/10.1016/j.jalgebra.2014.03.010}{On the probability of generating a monolithic group},
\emph{J. Algebra} \textbf{407} (2014), 413--433.

\bibitem{DV} A. W. M. Dress and E. Vallejo,
A simple proof for a result by Kratzer and Th\'evenaz concerning the embedding of the Burnside ring into its ghost ring,
\emph{J. Algebra} \textbf{154} (1993), 356--359.

\bibitem{GK} S. M. Gagola III and J. Kirtland,
\href{https://doi.org/10.1080/00927872.2025.2548423}{$2$-covering numbers of finite groups},
\emph{Comm. Algebra} \textbf{54} (2026), 1102--1112.

\bibitem{Ganz} D. Ganz,
\href{https://hexagonmath.org/2612.04758v1}{Undecidable companion counts in one piecewise isomorphism class},
Hexagon preprint 2612.04758v1 (2026).

\bibitem{GL} M. Garonzi and A. Lucchini,
\href{https://doi.org/10.1016/j.jalgebra.2014.08.046}{Covers and normal covers of finite groups},
\emph{J. Algebra} \textbf{422} (2015), 148--165.

\bibitem{Gluck} D. Gluck,
\href{https://doi.org/10.1215/ijm/1256047365}{Idempotent formula for the Burnside algebra with applications to the $p$-subgroup simplicial complex},
\emph{Illinois J. Math.} \textbf{25} (1981), 63--67.

\bibitem{HIO} T. Hawkes, I. M. Isaacs and M. \"Ozaydin,
\href{https://doi.org/10.1216/rmj-1989-19-4-1003}{On the M\"obius function of a finite group},
\emph{Rocky Mountain J. Math.} \textbf{19} (1989), 1003--1034.

\bibitem{KT} C. Kratzer and J. Th\'evenaz,
\href{https://doi.org/10.5169/seals-45403}{Fonction de M\"obius d'un groupe fini et anneau de Burnside},
\emph{Comment. Math. Helv.} \textbf{59} (1984), 425--438.

\bibitem{Larsen} M. Larsen,
\href{https://doi.org/10.1093/qmath/47.1.73}{On the conjugacy of element-conjugate homomorphisms II},
\emph{Quart. J. Math. Oxford Ser. (2)} \textbf{47} (1996), 73--85.

\bibitem{LSZ} H.-Y. Lin, E. Shinder and S. Zimmermann,
\href{https://doi.org/10.14231/AG-2023-024}{Factorization centers in dimension 2 and the Grothendieck ring of varieties},
\emph{Algebr. Geom.} \textbf{10} (2023), 666--693.

\bibitem{Nicolson} D. M. Nicolson,
The orbit of the regular $G$-set under the full automorphism group of the Burnside ring of a finite group $G$,
\emph{J. Algebra} \textbf{51} (1978), 288--299.

\bibitem{Nikolov} N. Nikolov,
\href{https://doi.org/10.4171/RMI/1333}{On profinite groups with positive rank gradient},
\emph{Rev. Mat. Iberoam.} \textbf{39} (2023), 1323--1347.

\bibitem{Reale} M. Reale,
\href{https://hexagonmath.org/2612.04501v1}{Universal reconstruction of finite systems of reversible moves},
Hexagon preprint 2612.04501v1 (2026).

\bibitem{Stacks} The Stacks Project Authors,
\href{https://stacks.math.columbia.edu/tag/03QR}{The Stacks Project, Tag 03QR}.

\bibitem{Tracey} G. M. Tracey,
\href{https://doi.org/10.1016/j.jalgebra.2016.04.021}{Generating minimally transitive permutation groups},
\emph{J. Algebra} \textbf{460} (2016), 380--386.
\href{https://arxiv.org/abs/1506.04256}{\mbox{arXiv:1506.04256}}.

\bibitem{Webster} B. Webster,
\href{https://doi.org/10.1016/j.jalgebra.2007.07.007}{Small linearly equivalent $G$-sets and a construction of Beaulieu},
\emph{J. Algebra} \textbf{317} (2007), 306--323.

\end{thebibliography}
\end{document}